\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.22in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{23,65,84}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Generalized jet dimensions and the sharp cubic threshold},
pdfauthor={},pdfsubject={Jet schemes, cubic cones and log discrepancies}]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\mm}{\mathfrak m}
\newcommand{\OO}{\mathcal O}
\newcommand{\Spec}{\operatorname{Spec}}

\newcommand{\edim}{\operatorname{edim}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Sing}{\operatorname{Sing}}
\newcommand{\lct}{\operatorname{lct}}
\newcommand{\mld}{\operatorname{mld}}
\newcommand{\rad}{\operatorname{rad}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\numberwithin{equation}{section}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Generalized jet dimensions\\[4pt]and the sharp cubic threshold\par}
\end{center}

\begin{abstract}
For a finite type scheme over an algebraically closed field, we
prove that jet dimensions normalized by the lengths of total-degree
truncations in $r$ variables converge to the supremum over all
finite local algebras of embedding dimension at most $r$. In two
variables the rectangular limit can be strictly smaller, even for
a normal integral surface. The proof collides disjoint copies of a
fixed test scheme while keeping a point of a maximal component in
the special fibre.

In characteristic zero we prove that nine variables suffice for
all two-parameter jets of the affine cone on a smooth projective cubic to be
integral normal complete intersections of expected dimension.
This bound is sharp. We determine the dimension of the fibre over
the vertex for every finite local test algebra of embedding
dimension at most two and the minimal log discrepancy along the
singular locus of each ordinary jet scheme. The main estimate
degenerates one parameter to a path of cubic and polar equations.
The second elementary divisor of a moving quadratic form controls
the loss at each step.
\end{abstract}

\section{Introduction}

Let $X$ be a nonempty scheme of finite type over an algebraically
closed field $k$. A finite local test algebra $A$ will mean a
commutative finite-dimensional local $k$-algebra with unit and
residue field $k$. Write $\ell(A)=\dim_k A$ and
$\edim A=\dim_k\mm_A/\mm_A^2$. Its jet scheme $J_A(X)$ parametrizes
maps from $\Spec A$ to $X$. The ordinary jet scheme of order $m$
is $J_m(X)=J_{k[t]/(t^{m+1})}(X)$. In particular, the subscript
$m$ in $J_m$ is one less than the length of that test.

For $X$ smooth of pure dimension $d$, the dimension of $J_A(X)$ is
$d\ell(A)$. Singularities can make this ratio larger. The choice
of test algebra then matters, even if one specifies the number of
generators of its maximal ideal. We address two questions of
Musta\c{t}\u{a} \cite[Questions 5.2 and 5.10]{survey}. The first
asks about the limiting effect of the shape of a truncation.
The second asks how many variables a homogeneous hypersurface must
have for its iterated jets to have the expected dimension and be
irreducible.

\subsection{Total degree and rectangular truncations}

For $r,m\ge1$ let
\[
  T_{r,m}=k[t_1,\ldots,t_r]/(t_1,\ldots,t_r)^m,\qquad
  H_{r,m}=\ell(T_{r,m})=\binom{m+r-1}{r}.
\]
For a tuple $\mathbf p=(p_1,\ldots,p_r)$ of positive integers put
\[
      B_{\mathbf p}=k[t_1,\ldots,t_r]/(t_1^{p_1},\ldots,t_r^{p_r}).
\]
These last tests describe iterated ordinary jets by the functorial
definition. We consider the invariants
\begin{align*}
  \alpha_r(X)&=\sup_{\mathbf p}
                \frac{\dim J_{B_{\mathbf p}}(X)}{\prod_i p_i},\\
  \beta_r(X)&=\sup_{m\ge1}\frac{\dim J_{T_{r,m}}(X)}{H_{r,m}},\\
  \gamma_r(X)&=\sup_{\edim A\le r}
                \frac{\dim J_A(X)}{\ell(A)} .
\end{align*}
Our $\gamma_r$ allows ungraded tests. All dimensions refer to Krull
dimension and ignore nilpotents only when measuring dimension.

\begin{theorem}\label{th:limit}
For every $r\ge1$ one has
\begin{align}
 \lim_{m\to\infty}\frac{\dim J_{T_{r,m}}(X)}{H_{r,m}}
       &=\beta_r(X)=\gamma_r(X),\label{eq:limit}\\
 \lim_{\min_i p_i\to\infty}
       \frac{\dim J_{B_{\mathbf p}}(X)}{\prod_i p_i}
       &=\alpha_r(X)\le\beta_r(X).\label{eq:box}
\end{align}
The supremum in $\gamma_r$ is unchanged if one uses only standard
graded tests, or only monomial tests. For the normal integral
surface $X=V(x^2+y^{11}+z^{11})\subset\A^3$ in characteristic
zero,
\[
       \alpha_2(X)\le1+\sqrt3
          <3-\frac14-\frac{2}{121}\le\beta_2(X).
\]
\end{theorem}

For $r=2$, formula \eqref{eq:limit} gives a limit in the question
about a limsup in \cite[Question 5.2]{survey}. The comparison also
addresses the grading issue in the definition of $\gamma$ following
Example 5.3 there. The rectangular statement extends the limiting
description in \cite[Section 5]{survey}. Our proof does not assume
that the sizes of the sides tend to infinity at comparable rates.

The common value in \eqref{eq:limit} sees more local data as $r$
increases. Let $e$ be the largest tangent dimension of $X$ at a
closed point. If $e>\dim X$, take $D$ to be the largest order of
the first relation in a minimal formal presentation at a point
where the tangent dimension is $e$. We will prove
\[
       D^{-r}\le e-\gamma_r(X)\le eD^{-r}.
\]
This makes both $e$ and $D$ recoverable from the sequence.

\subsection{The cubic threshold}

For the next statements assume $\operatorname{char} k=0$. Let $f$
be a homogeneous cubic in $n$ variables defining a smooth projective
hypersurface, and $X=V(f)\subset\A^n$ its affine cone. The centre
map $\pi_A:J_A(X)\to X$ evaluates at the residue field.

\begin{theorem}\label{th:cubic}
Suppose $n\ge9$. For every finite local test algebra $A$ with
$\edim A\le2$ put $L=\ell(A)$ and $q=\ell(A/\mm_A^3)$. Then
$J_A(X)$ is an integral normal complete intersection, and
\begin{align}
  \dim J_A(X)&=(n-1)L,\label{eq:total}\\
  \dim\pi_A^{-1}(0)&=(n-1)L-n+q.\label{eq:vertex}
\end{align}
The vertex fibre is a complete intersection in $\mm_A^{\,\oplus n}$
and is the singular locus of $J_A(X)$ as a set. The polynomial maps
\[
     A^{\oplus n}\longrightarrow A,\qquad
     \mm_A^{\,\oplus n}\longrightarrow\mm_A^3,\qquad x\longmapsto f(x)
\]
are faithfully flat. For $2\le n<9$ even rectangular tests can have
dimension greater than $(n-1)L$.
\end{theorem}

In particular the assertion is uniform over smooth projective
cubics. We do not claim that the vertex fibre in
\eqref{eq:vertex} is reduced. The singular locus here is taken
inside the entire jet scheme, and the formula does not identify
its scheme structure.

\begin{cor}\label{th:mld}
Under the hypotheses of Theorem~\ref{th:cubic} with $n\ge9$, put
$Y=J_m(X)$ and $W=\Sing Y$. Then
\[
     \mld_W(Y)=
       \begin{cases}
          n-3 & m=0,\\
          n-5 & m=1,\\
          n-6 & m\ge2 .
       \end{cases}
\]
Every ordinary jet scheme of $X$ is terminal.
\end{cor}

The dimension convention for $\mld$ is that a divisor on a smooth
variety has log discrepancy one for the empty boundary. The
subscript $W$ allows centres contained in $W$.

\subsection{Background and plan}

For locally complete intersection varieties in characteristic zero,
the connection between ordinary jet schemes and singularities was
developed by Musta\c{t}\u{a} \cite{canonical,pairs}, Ein,
Musta\c{t}\u{a} and Yasuda \cite{emy}, and Ein and
Musta\c{t}\u{a} \cite{em}. In particular irreducibility of all
ordinary jets detects canonical singularities in this setting.
Ishii \cite{ishii} studied implications from properties of jet
schemes to those of the base. Ishii, Sannai and Watanabe
\cite[Theorem 1.2]{isw} proved rational singularities of all
ordinary jets of degree-$d$ homogeneous hypersurfaces in at least
$d^2$ variables under algebraic independence of the coefficients
over $\QQ$. Their result is the instance discussed in
\cite[Remark 5.11]{survey}. Theorem~\ref{th:cubic} handles the
cubic case of two iterations without a genericity assumption.
The necessary inequality $n\ge d^r$ for all $r$-fold iterated
jets to have pure dimension appears in
\cite[Proposition 5.8]{survey}. We include a direct obstruction
using just one square in the cubic case. The question for
arbitrary degrees and arbitrary numbers of iterations is outside
the assertions of this paper.

The two theorems use opposite dimension comparisons. To prove
Theorem~\ref{th:limit} we seek large families of jets. We
interpolate on many translates of a fixed local scheme, then
collide them. Because the family of maps need not be proper,
the specialization of one chosen constant map is important.
To prove Theorem~\ref{th:cubic} we need upper bounds on families
centred at the vertex. We replace the cubic equations in one
parameter by a path of cubic and polar equations over a truncated
discrete valuation ring. For each edge the rank of a quadratic
form can deteriorate. We estimate that loss by a second elementary
divisor and show that the preceding vertex has already lost enough
parameters to pay for it. The local estimates on quadrics occupy
Sections~\ref{sec:critical}--\ref{sec:seven}. The path argument
and the passage to arbitrary test algebras follow in
Sections~\ref{sec:edge}--\ref{sec:quotient}.

\section{Test algebras and changes of filtration}\label{sec:filtration}

\subsection{Mapping schemes and centres}

For a $k$-scheme $U$, the defining bijection is
\[
 \operatorname{Hom}_k(U,J_A(X))
        =\operatorname{Hom}_k(U\times_k\Spec A,X).
\]
For example, write $X$ on an affine chart as the common zero scheme
of $c$ polynomials in $s$ coordinates. Substitute $s$ elements of
$A$ with independent scalar coordinates in a basis of $A$ and
equate the coefficients of every polynomial to zero. This gives
$c\ell(A)$ scalar equations in $s\ell(A)$ variables, representing
the desired functor there. Since the source thickening does not
change the underlying topological space, a map factors through an
open set precisely when its centre does. Thus the construction
glues, as in \cite[Section 2]{survey}. The same substitution works
for a family of algebra structures on a fixed free module, with
polynomial structure constants on the base.

On a smooth chart with an \'etale map to $\A^d$, the unique lifting
property for nilpotent thickenings identifies the centre map with
the pullback of the centre map for $\A^d$. Its fibres are affine
spaces of dimension $d(\ell(A)-1)$ and the map is locally trivial
on the chart. For a general $X$, at a closed point $x$ of tangent
dimension $e_x$, choose a presentation
\begin{equation}\label{eq:formal}
        \widehat{\OO}_{X,x}=k[[y_1,\ldots,y_{e_x}]]/I_x,\qquad
                           I_x\subset(y_1,\ldots,y_{e_x})^2 .
\end{equation}
Indeed lifts of a basis of the cotangent space generate the
completed ring topologically by successive approximation. To
describe the fibre at $x$, send each $y_i$ to an element of
$\mm_A$ and impose the relations. This also gives the scheme
structure of the fibre, since the prescribed centre forces the
images into the nilpotent ideal even with coefficients in an
arbitrary base algebra. In particular
\[
        \dim \pi_A^{-1}(x)\le e_x(\ell(A)-1).
\]
Taking a maximum over centres gives
$\dim J_A(X)\le\dim X+e(\ell(A)-1)\le e\ell(A)$.
The use of closed points suffices by the dimension theorem for
fibres over a finite type base. Thus all suprema above are finite.

\subsection{Specialization with a fixed centre}

\begin{prop}\label{prop:filtration}
For every locally closed $Z\subset X$,
\[
       \dim\pi_A^{-1}(Z)\le
          \dim\pi_{\gr_{\mm_A}A}^{-1}(Z).
\]
Moreover at a fixed maximal ideal Hilbert function a monomial
quotient of a polynomial ring achieves the maximum of the left
side among local tests with that function.
\end{prop}
\begin{proof}
Take a basis $e_0=1,e_1,\ldots,e_{L-1}$ adapted to the powers of
$\mm_A$, with $e_i$ of order $w_i$. A nonzero structure constant
$c_{ijh}$ in $e_ie_j=\sum_h c_{ijh}e_h$ requires
$w_h\ge w_i+w_j$. Modify each nonzero constant over the parameter
line with coordinate $u$ by
\[
                       c_{ijh}u^{w_h-w_i-w_j}.
\]
Away from $u=0$ this algebra receives an isomorphism from $A$
sending $e_i$ to $u^{w_i}e_i$. Associativity and the unit identity
are polynomial identities, so hold on the entire line. At zero
we obtain the associated graded algebra.

It suffices to work over affine charts retaining the dimension of
the locally closed locus in question. Choose an irreducible
component of that locus, give it its reduced structure, and take
its product with the punctured line in the displayed trivialization.
Take the closure in the family restricted to centres in $Z$.
Any closed point of the component extends to $u=0$ by the same
formula because every exponent $w_i$ is nonnegative. Its centre is
unchanged. The closure therefore meets the special fibre. It has
dimension one more than the original component and cutting it by
$u=0$ loses at most one dimension by the principal ideal theorem.
This proves the first assertion. Empty loci require no argument.

For the second assertion write the associated graded ring as a
quotient of a polynomial ring on $\edim A$ variables by a
homogeneous ideal. Choose the basis of standard monomials for
graded lexicographic order. A product requiring reduction is a
combination of strictly smaller monomials of its degree. Choose
positive integer weights on the variables making a smaller
monomial have strictly larger weight within each relevant degree.
For instance use negatives of successively decreasing powers of a
radix larger than all occurring degrees, then add a sufficiently
large common constant to each variable weight. This works because
the common constant contributes the same amount at fixed degree.
Only degrees with nonzero products matter.

Repeat the scaling above with the resulting monomial weights.
Exactly the unreduced standard products survive at $u=0$, giving
the quotient by the initial monomial ideal. Length and every
graded dimension are unchanged. At fixed colength $L$ there are
only finitely many such monomial ideals, since every standard
monomial has degree less than $L$ by counting its successive
divisors. Taking a maximum over these ideals proves the claim.
\end{proof}

The signs of the exponents change in the next specialization. That
is why the preceding extension of every point cannot simply be
used again.

\section{Interpolation and collision}\label{sec:collision}

\subsection{A family with many independent centres}

Fix a standard graded local algebra $A$ of length $L$ and embedding
dimension at most $r$. Choose $a\ge1$ with $\mm_A^a=0$, and a
graded presentation as a quotient of $k[t_1,\ldots,t_r]$. Extra
variables may map to zero. For the next argument write
$H_m=H_{r,m}$ and $T_m=T_{r,m}$.

\begin{lemma}\label{lem:interpolate}
If $m>a$, one can place
\[
                 N=\left\lceil H_{m-a}/L\right\rceil
\]
disjoint translates of $\Spec A$ in $\A^r$ so that the polynomials
of total degree less than $m$ map onto the algebra $B=A^N$ of
their union.
\end{lemma}
\begin{proof}
Suppose $j<N$ copies have been placed and surjectivity holds for
them. Since $jL<H_{m-a}$ some nonzero polynomial $g$ of degree
less than $m-a$ vanishes scheme-theoretically on these copies.
Choose the next point away from its zero set. The field is infinite,
and the chosen point differs from every previous centre. On the
new translate $g$ is a unit. Polynomials of degree less than $a$
already span the coordinate algebra of the translate, by expanding
around its centre and using $\mm_A^a=0$. Multiplying them by $g$
therefore corrects any missing value on the new copy without
changing any value on the earlier ones. The products have degree
less than $m$. This proves the induction starting at $j=0$.
\end{proof}

In particular
\begin{equation}\label{eq:vol}
                 H_{m-a}\le NL\le H_m .
\end{equation}
We next give a dimension assertion that applies both to this
configuration of translates and to a rectangular grid.

\begin{lemma}[Collision]\label{lem:collision}
Suppose $N$ disjoint translates as above have algebra $B=A^N$.
Give it the increasing filtration by images of polynomials of
degree at most $j$ and write $G$ for the associated graded algebra.
Then
\[
                       \dim J_G(X)\ge N\dim J_A(X).
\]
\end{lemma}
\begin{proof}
Let $b=\dim J_A(X)$ and choose a component of dimension $b$.
The multiplicative group acts through the grading of $A$ and
preserves that component. Indeed the closure of the image of
the product of the group with the component is irreducible and
contains the component. The action extends to the parameter zero
by sending all positive degrees to zero. Hence the component
contains a constant jet at some closed point $x$ of $X$. Pass to
an affine neighborhood of $x$. The chosen component there still
has dimension $b$ because it meets the open set.

Choose a basis of $B$ starting with $1_B$ and adapted to the
increasing degree filtration. If its degrees are $w_i$, a nonzero
product coefficient $c_{ijh}$ now satisfies $w_h\le w_i+w_j$.
Use the family of multiplications
\[
                      c_{ijh}u^{w_i+w_j-w_h}.
\]
It has special algebra $G$, a standard graded local algebra with
degree-zero part $k$. Over the punctured line the isomorphism
from $B$ sends the $i$th basis element to $u^{-w_i}$ times
itself. In particular the isomorphism may have poles on elements
of positive filtration degree.

Work with the affine substitution scheme for this family of
algebras. Over $u\ne0$ the mapping scheme from $B$ is a product
of $N$ copies of $J_A(X)$ on the chosen chart. Take the product
of the $N$ chosen components with the punctured line and its
closure in the family. The reduced product is irreducible over
the algebraically closed field. The closure thus has dimension
$Nb+1$. Its intersection with $u=0$ is nonempty for a specific
reason. Use on every copy the same constant map to $x$. Its
coordinate entries are $x_j1_B$ and the unit has weight zero.
This point extends as a constant section of the family.
Only this one section is needed. Requiring the centres to agree
on the whole product would give a different dimension count.
Cutting by $u=0$ proves the lower bound.
\end{proof}

\subsection{Recovering the missing coefficients}

\begin{lemma}\label{lem:restore}
Let $T\to G$ be a graded surjection of finite standard graded
local algebras. For an affine scheme $U$ cut out by $c$ equations,
\[
      \dim J_T(U)\ge\dim J_G(U)-c\big(\ell(T)-\ell(G)\big)
\]
whenever $U$ is nonempty.
\end{lemma}
\begin{proof}
Take a homogeneous unital vector space splitting of the surjection
and lift all coordinates of a component of maximum dimension of
$J_G(U)$ by this splitting. On its reduced image the values of
the equations lie in the kernel. Equating to zero the coefficients
of that kernel imposes at most $c(\ell(T)-\ell(G))$ equations.
Their common zero locus on this image is nonempty. As in
Lemma~\ref{lem:collision}, the grading forces the chosen component
to contain a constant jet, which lifts to a constant jet.
The dimension bound for an intersection by that many equations
proves the assertion.
\end{proof}

\begin{proof}[Proof of the limits in Theorem~\ref{th:limit}]
Fix any $A$ as in the supremum. By
Proposition~\ref{prop:filtration}, we may first pass to its
associated graded algebra, replacing the numerator by a possibly
larger number $b$ at the same length. Keep the affine chart of
Lemma~\ref{lem:collision} with its $c$ equations fixed as $m$
varies. For the translates of Lemma~\ref{lem:interpolate}, the
filtration on $B$ is exhausted in degree $m-1$, so $G$ is a
graded quotient of $T_m$. The two preceding lemmas give
\[
    \frac{\dim J_{T_m}(X)}{H_m}
          \ge\frac bL-\left(\frac bL+c\right)
                            \frac{H_m-NL}{H_m}.
\]
For the fixed test the error is $O(1/m)$ by \eqref{eq:vol}.
Taking the lower limit proves a bound by each individual test
ratio. Taking their supremum and using the reverse bound for
each $T_m$ proves \eqref{eq:limit}. No uniform error over all
possible tests is asserted. Proposition~\ref{prop:filtration}
also gives the monomial assertion.

For boxes fix side lengths $a_i$ and let $d_i=\lfloor p_i/a_i\rfloor$,
taking all $p_i\ge a_i$. Choose $d_i$ distinct scalars in each
coordinate and place the translated box schemes on the resulting
grid. Their union is defined by the $r$ univariate polynomials
\[
                       \prod_\lambda(t_i-\lambda)^{a_i}
\]
by the Chinese remainder theorem applied in each variable.
The associated graded ideal for total degree contains the leading
powers $t_i^{a_id_i}$. The corresponding box has the same length
as the union, so these powers give exactly the associated graded
algebra. It is a quotient of the box with sides $p_i$. Apply
Lemmas~\ref{lem:collision} and~\ref{lem:restore}. The missing
proportion is
\[
              1-\prod_i\frac{a_i d_i}{p_i}
                 \le\sum_i\frac{a_i}{p_i},
\]
which tends to zero. This proves the rectangular limit by the
same lower-limit argument. The inequality in \eqref{eq:box}
follows from the allowed embedding dimensions.
\end{proof}

\section{Separating the limits and recovering local data}
\label{sec:examples}

\subsection{A normal surface}

\begin{proof}[Proof of the strict comparison in Theorem~\ref{th:limit}]
Take $X=V(x^2+y^{11}+z^{11})$ in characteristic zero.
The polynomial $y^{11}+z^{11}$ has distinct linear factors.
Its negative is therefore not a square in $k(y,z)$, proving
integrality by the quadratic equation. The only singular point is
the origin. The hypersurface is Cohen--Macaulay and regular in
codimension one, hence normal.

In $T_{2,m}$ it suffices to impose orders
$\lceil m/2\rceil,\lceil m/11\rceil,\lceil m/11\rceil$ on
$x,y,z$, respectively. Indeed all three summands then vanish
separately. The codimension in the space of all triples is the
sum of $H_{2,j}$ for these three values of $j$, so the total-degree
limit gives
\[
                       \beta_2(X)\ge3-\frac14-\frac2{121}.
\]
For the other direction of comparison it suffices by
\eqref{eq:box} to take square boxes
$A=k[s,t]/(s^m,t^m)$ of length $L=m^2$. Let $h$ be the
codimension of a component of $J_A(X)$ in $A^{\oplus3}$. If $x$
vanishes identically on the component, $h\ge L$. Otherwise choose
the first nonzero monomial $s^it^j$ of $x$ at a general point in
increasing total degree with lexicographic tie breaking. Its
coefficient is nonzero on an open subset and all earlier ones
vanish identically there.

Multiplying $x$ by $s^at^b$ for $0\le a<m-i$, $0\le b<m-j$
gives linearly independent elements of $A$. The indicated first
monomial survives and remains first in each product, with distinct
resulting exponents. As the differential of the defining equation
in the $x$ direction is multiplication by $2x$, the tangent space
bound gives
\[
                    h\ge(m-i)(m-j)\ge L-m(i+j).
\]
On the other hand the vanishing of all coefficients of $x$ below
total degree $i+j$ gives $h\ge m(m+1)/2$ if $i+j\ge m$. In the
remaining range put $v=(i+j)/m$. We have
\[
                  \frac hL\ge\max\{v^2/2,1-v\}\ge 2-\sqrt3.
\]
The minimum occurs at the intersection $v=\sqrt3-1$. This proves
the upper bound $\alpha_2(X)\le1+\sqrt3$. Finally
$2-\sqrt3>1/4+2/121$, as follows on squaring the positive
quantities $2-1/4-2/121$ and $\sqrt3$. This proves strictness.
\end{proof}

The two inequalities use different features of the equation. For
the rectangular bound the rank in just one variable is enough.
For the total-degree bound high orders in the other variables give
a linear family of solutions. Neither argument requires determining
the components of either jet scheme.

\subsection{Products of powers}

\begin{prop}\label{prop:mono}
Let $X=V(\prod_{i=1}^n x_i^{a_i})\subset\A^n$, where $a_i$ are
positive integers. For $r\ge2$,
\[
        \gamma_r(X)=
             n-\left(\sum_i a_i^{r/(r-1)}\right)^{1-r}.
\]
For $r=1$ the value is $n-1/\max_i a_i$.
\end{prop}
\begin{proof}
Write $v_i$ for the total-degree order of the $i$th coordinate
in $T_{r,m}$, giving a zero coordinate order $m$. The equation is
equivalent to $\sum_i a_i v_i\ge m$. Indeed when the sum is less
than $m$ the product of the initial forms survives by the domain
property of the polynomial ring. Thus the solution set is a
finite union of linear spaces imposing lower bounds $v_i$ on
the orders, with the chosen bounds satisfying the inequality.
Their codimensions are $\sum_i H_{r,v_i}$ with $H_{r,0}=0$.

Uniformly over $0\le v\le m$, one has
$H_{r,v}/H_{r,m}=(v/m)^r+O_r(1/m)$ by the product formula.
The limiting minimum is the minimum of $\sum_i u_i^r$ over
$0\le u_i\le1$, $\sum_i a_i u_i\ge1$. Indeed rounding each
$m u_i$ up is feasible with an error tending to zero in the
objective. For $r>1$ H\"older's inequality gives the displayed
answer, with equality at
\[
                     u_i=\frac{a_i^{1/(r-1)}}
                                     {\sum_j a_j^{r/(r-1)}}.
\]
For $r=1$ place all the required weight at an index of largest
$a_i$. Apply Theorem~\ref{th:limit}.
\end{proof}

This recovers the two-variable formula of
\cite[Example 5.3]{survey}. For $X=V(x^d)$ it gives
$1-d^{-r}$, distinguishing all successive embedding dimension
bounds for $d>1$.

\subsection{The order of a first equation}

Let $e=\max_x e_x$, with $x$ ranging over closed points. If
$e=\dim X$ the ordinary point test and the bound of
Section~\ref{sec:filtration} give $\gamma_r(X)=e$ for every $r$.
Suppose $e>\dim X$. For $e_x=e$ let $d_x$ be the least order of
a nonzero element of $I_x$ in \eqref{eq:formal}. It is finite
since the local dimension is less than $e$. It is intrinsic as
the first degree where the natural map from the symmetric algebra
on the cotangent space to the associated graded local ring has
a kernel.

\begin{prop}\label{prop:rate}
The maximum $D$ of these $d_x$ is finite and
\[
                 D^{-r}\le e-\gamma_r(X)\le eD^{-r}.
\]
In particular the sequence determines $e$ by its limit and $D$
by $\lim_{r\to\infty}(e-\gamma_r(X))^{1/r}=1/D$.
\end{prop}
\begin{proof}
On the closed maximum tangent dimension stratum the condition
$d_x\ge j$ is equivalent to
\[
           \ell(\OO_{X,x}/\mm_x^j)=\binom{e+j-1}{e}.
\]
This is the maximum possible length. It is a closed condition.
On each affine chart the module of principal parts of order $j-1$
is coherent and has that truncated local ring as its fibre at a
closed point. Explicitly one takes the coordinate ring of the
product modulo the $j$th power of the diagonal ideal as a module
over the first factor. The differences of the generators of the
two factors of degrees below $j$ span it over the first factor.
Fibre dimension is upper semicontinuous. The decreasing closed
sets stabilize by Noetherianity and their intersection has no
closed point, so some set is empty.

Write $H_m=H_{r,m}$. At a centre with $e_x=e$, choose a relation
of order $d_x$ and a direction $v\in k^e$ where its first
homogeneous term does not vanish. Inside the space of $e$ entries
in the maximal ideal of $T_{r,m}$, take the linear subspace of
tuples $v g$ for $g$ of positive order and degree less than
$\lceil m/d_x\rceil$. On this line of directions the relation is
a nonzero scalar times the $d_x$th power times a unit. If $g\ne0$,
its power survives. Hence this subspace meets the fibre only at
the zero tuple. Every component of the fibre contains zero by
scaling the parameters of $T_{r,m}$. The intersection inequality
at zero therefore bounds the codimension of each component below
by
\[
           H_{\lceil m/d_x\rceil}-1
                      \ \ge\ H_{\lceil m/D\rceil}-1.
\]
At a smaller tangent dimension the entire fibre has dimension at
most $(e-1)(H_m-1)$, which gives at least this much saving relative
to $e(H_m-1)$. Adding at most $\dim X$ for centres and using
\eqref{eq:limit} proves the lower bound on $e-\gamma_r$.

Conversely at a point attaining $D$, every tuple all of whose
entries have order at least $\lceil m/D\rceil$ satisfies all the
relations. This gives a fibre dimension at least
$e(H_m-H_{\lceil m/D\rceil})$. Taking the limit proves the other
bound, and the assertions on the successive limits follow.
\end{proof}

\subsection{Only first jets in each iteration}

There is a related limit with no fixed bound on the number of
parameters. Set $A_j=k[t_1,\ldots,t_j]/(t_1^2,\ldots,t_j^2)$,
so that $J_{A_j}(X)$ is obtained by $j$ applications of the
ordinary tangent scheme functor.

\begin{cor}
At every closed point $x$,
\[
      \lim_{j\to\infty}2^{-j}\dim\pi_{A_j}^{-1}(x)=e_x,\qquad
      \lim_{j\to\infty}2^{-j}\dim J_{A_j}(X)=e.
\]
For an integral variety $X$, all these tangent iterations are
irreducible if and only if $X$ is smooth.
\end{cor}
\begin{proof}
The upper bound follows from \eqref{eq:formal}. For the lower
bound choose $c$ generators for $I_x$. Put $a=\lceil j/3\rceil$. Sending every
variable into $\mm_{A_j}^a$ puts the relations in
$\mm_{A_j}^{2a}$. The common zero set contains zero and has
dimension at least
\[
              e_x\dim_k\mm_{A_j}^a-c\dim_k\mm_{A_j}^{2a}.
\]
Under the uniform distribution on the squarefree monomials,
degree has mean $j/2$ and variance $j/4$, being a sum of $j$
independent binary indicators. Chebyshev's inequality shows that
the two vector space dimensions divided by $2^j$ tend to one and
zero respectively. This gives the first limit. Taking a point
with $e_x=e$ and using the global upper bound gives the second.
For a singular integral variety a singular closed point has
$e_x>\dim X$. Its fibre thus eventually exceeds the dimension of
the nonempty smooth open over the regular locus, excluding
irreducibility. For a smooth integral variety the locally trivial
description proves irreducibility.
\end{proof}

\section{Codimension and contact orders}\label{sec:contacts}

From now on the field is algebraically closed of characteristic
zero. Set $B_N=k[t]/(t^N)$ for $N\ge1$. A condition of length
$j$, $0\le j\le N$, means vanishing modulo $t^j$ and gives $j$
scalar equations. We write $\ord g$ for the order of an element
of $B_N$, giving zero the order $N$. Codimension of a constructible
set means codimension of its closure in the full space specified,
with the empty set of infinite codimension. All coefficient counts
are counts of dimensions over $k$.

\subsection{Rules for homogeneous systems}

We collect the dimension comparisons used for the second theorem.
In a vector space, every component of the zero set of homogeneous
equations of positive degree contains zero. The same holds for
positive weighted degrees. This follows as in
Lemma~\ref{lem:collision} by the connected scaling action.
Consequently the following rules hold.
\begin{enumerate}
\item Adding $b$ homogeneous scalar equations raises codimension
by at most $b$. Indeed their intersection with any chosen
maximal-dimensional component contains zero, so the dimension
theorem applies there. In particular if a system has codimension
equal to its number of equations, every subsystem has that
property.
\item Restriction to a linear subspace gives a lower bound on the
original codimension. Intersect a component of maximum dimension
with the subspace at zero and subtract the codimension of that
subspace from the ambient dimension as well.
\item In a polynomial family over the affine line, assume the
punctured family is trivial in algebraic coordinates and the
components of the fibres there contain zero. The dimension of
the special fibre is at least the general dimension. The closure
of a maximal component over the punctured line contains the zero
section, and one cuts by the parameter at zero. In particular we
may keep terms of least weight in each equation by scaling
variables and dividing out the corresponding parameter powers.
The weights used to select terms can differ from those of the
contraction to zero.
\end{enumerate}

For an inhomogeneous system $g_i=0$ on an affine space one may
bound its codimension below by that of the system of top
homogeneous terms. Even a prescribed degree above the actual
degree is allowed, giving zero as the corresponding term. To
see this, intersect the projective closure of a positive-dimensional
component with the hyperplane at infinity. A component of dimension
$d$ yields a set of dimension at least $d-1$ there, annihilated
by the specified top forms. Its affine cone has dimension at least
$d$. For a zero-dimensional component the assertion is immediate
when the specified degrees are positive. This last comparison
will be used after fixing several initial coefficients of a vector.

\subsection{Log canonicity as a contact estimate}

We recall the precise external results about singularities that
we use. On a smooth variety $U$ of dimension $d$, for regular
functions $g_i$ and real coefficients $c_i\ge0$, the pair with
boundary $\sum_i c_i\operatorname{div}(g_i)$ is log canonical
if and only if for all nonnegative integers $m_i$ the locus
\begin{equation}\label{eq:contact}
       \{x\in J_{N-1}(U):\ord g_i(x)\ge m_i\text{ for all }i\}
\end{equation}
has codimension at least $\sum_i c_i m_i$, for
$N\ge\max(1,m_1,\ldots,m_s)$. This follows from the contact
formula for discrepancies \cite[Theorem 7.4 and Remarks 7.5--7.6]{em},
see also \cite{pairs,elm,emy}. Codimension is measured in
dimension $dN$, and changing $N$ beyond the necessary length just
adds free coordinates.

We also use the local version at a specified closed point $p$.
Here one imposes the extra condition $x(0)=p$ in
\eqref{eq:contact}, still measuring codimension in dimension $dN$.
The same inequalities for all lengths are equivalent to log
canonicity in a neighborhood of $p$. In fact they say that the
minimal log discrepancy with centre contained in $\{p\}$ is
nonnegative. To recall why a bad centre through $p$ is detected,
take a log resolution on which a component with coefficient
greater than one has image containing $p$. At a point of that
component over $p$, blowing up the point and then repeatedly the
intersection of the newest exceptional divisor with the selected
component yields negative log discrepancy over $p$. In the simple
normal crossing coordinates the successive log discrepancies
decrease by the excess of the selected coefficient over one.
For a curve the point itself suffices. The converse follows
directly from the definition of log canonicity.

Thus local estimates on smooth germs can be made in formal
coordinates. Jets centred at the point substitute elements in
$tB_N$, so only finite expansions occur. Coordinate changes with
invertible linear part give bijective polynomial changes on these
coefficients, and a unit in a local equation has no effect on its
order. Below, saying a formal germ has \emph{threshold at least}
$c$ means precisely the centred inequalities for a single
equation with coefficient $c$. For algebraic germs this agrees
with $\lct_p(g)\ge c$. We use adjunction only for algebraic
divisors. In particular no algebraization of a formal splitting
is needed.

We use inversion of adjunction for a normal Cartier hypersurface
$D$ in a smooth variety $U$. If $G$ is an effective divisor
not containing $D$, log canonicity of $(D,G|_D)$ implies that
of $(U,D+G)$ near $D$. This is the normal Cartier case of
Kawakita \cite{kawakita}. The exact minimal log discrepancy
form for normal local complete intersections will be recalled in
Section~\ref{sec:discrepancy}. These results are used over an
algebraically closed field of characteristic zero. Alternatively
all data for a particular finite-dimensional estimate can be
defined over a finitely generated extension of $\QQ$ and taken
to $\C$. Dimensions are invariant under field extension.

\subsection{Initial forms and elementary estimates}

For the centred contact estimates one may restrict to a linear
slice through the point. The coefficient spaces after centring
are cones under $t\mapsto u t$, which gives each coefficient of
$t^i$ weight $i>0$. A restriction to $d'$ variables removes
$(d-d')(N-1)$ available coordinates, while the ambient dimension
used to measure codimension drops by $(d-d')N$. Hence the
codimension on the slice is a lower bound. One may also replace
a germ by its terms of least positive-variable weight, or set
a variable equal to zero by scaling it to zero in a designated
equation when the other equations are preserved. In all cases
the comparison follows from rule 3 using the separate positive
$t$-weights on centred coefficient spaces. This reasoning applies
to power series, since the truncated substitutions are polynomial.
For homogeneous equations in the original variables a global
estimate at zero implies the same threshold everywhere since the
non-log-canonical locus is closed, is stable under scalar
multiplication, and if nonempty contains zero. Closedness follows
by taking the images of offending components on a log resolution.

Here are some consequences used repeatedly.
\begin{enumerate}
\item A homogeneous cubic admitting a three-dimensional linear
section defining a smooth plane cubic has threshold at least one.
In three variables blow up zero. The exceptional coefficient in
the log pullback is $3-2=1$, and the strict transform is smooth
and transverse to the exceptional divisor. The slice comparison
and homogeneity prove the assertion. For related bounds on
homogeneous hypersurfaces see \cite{homogeneous}.
\item A nonzero cubic which is not a scalar times a cube of a
linear form has threshold at least $1/2$. A general binary section
has no factor of multiplicity three. This follows by choosing a
line transverse to the reduced projective factors and avoiding
their pairwise intersections and singular loci, or directly for
a binary form. Blowing up the origin of the binary plane resolves
the product of lines. With coefficient $1/2$ their coefficients
are at most one and the exceptional coefficient is $3/2-1$.
The same argument works for a binary quartic with all
multiplicities at most two, where the exceptional coefficient
is $4/2-1$.
\item A nonzero quadratic gives threshold at least $1/2$, and
a quadratic of rank at least two gives threshold one. Restrict
to a square in one variable or to two independent factors in
two variables. These assertions also apply to an initial
quadratic of a germ.
\end{enumerate}

We record two further elementary estimates to handle higher
terms. If $g\in B_N$ has order $j$, the solutions $z\in B_N$
of $z^2=g$ have codimension at least $N-j/2$. For $j=N$ the
order of $z$ is at least $\lceil N/2\rceil$. For $j<N$ a
solution requires even $j$ and after removing $t^{j/2}$ the unit
root is determined up to sign modulo $t^{N-j}$. This gives the
bound including the initial zero coefficients. As a result,
if $G$ has threshold at least $1/2$, the germ $z^2+G$ in an
extra variable has threshold at least one. For contact of length
$N$ stratify by $j=\ord G$. The variables of $G$ contribute at
least $j/2$ conditions and the square equation contributes at
least $N-j/2$. Insisting on a centred root can only increase
the codimension.

Finally, $z^3+c w^4$ with $c\ne0$ has threshold at least $1/2$.
To verify this without any threshold formula, stratify by
$j=\ord w^4$ at length $N$. For $j<N$ the same unit-root argument
for cubes gives codimension at least
$j/4+N-2j/3=N-5j/12$ in the two variables. For $j=N$ the bound
is $N/4+N/3$. Both suffice. In particular a germ whose initial
form for weights four and three on $z,w$ is $z^3+c w^4$ satisfies
the required threshold.

\section{Critical points of a cubic and a quadric}\label{sec:critical}

We need bounds for simultaneous contact with a cubic $C$ and a
quadric $Q$ in five or seven variables. The difficult nonzero
points are those where the two differentials are dependent.
First we isolate a calculation with critical germs, making
explicit the fourth-order term that survives when a cubic
restriction is a cube.

\subsection{Two terms after splitting off squares}

Let a formal germ $F$ at zero have zero constant and linear terms.
Write its homogeneous parts as $F_2,F_3,F_4,\ldots$. Let $V$ be
the kernel of its Hessian and choose a complement $U$ with
invertible Hessian matrix $D$. In coordinates $(u,w)\in U\oplus V$
one has $F_2=\tfrac12 u^{\mathsf T}D u$. Define
\[
        G_3(w)=F_3(0,w),\qquad
        \lambda(w)=dF_3(0,w)|_U .
\]
We view $\lambda$ as a column of coefficients on $U$.

\begin{lemma}\label{lem:splitting}
One can split off the nonsingular quadratic part by a formal
change of variables, leaving a germ $G$ on $V$ of order at least
three with first two possible homogeneous terms
\begin{equation}\label{eq:quartic}
        G_3(w),\qquad
        G_4(w)=F_4(0,w)-
                   \tfrac12\lambda(w)^{\mathsf T}D^{-1}\lambda(w).
\end{equation}
The cubic on the Hessian kernel, and the value of this quartic on
the singular locus of that cubic, are invariant under formal
coordinate changes and multiplication by a unit, up to the
induced linear change and the same nonzero scalar. They are
unchanged by adjoining an independent nonsingular quadratic form.
\end{lemma}
\begin{proof}
Solve $\partial_u F=0$ formally for $u=g(w)$, which is possible
by recursive solution of each homogeneous degree with linear
coefficient $D$. The order-two term is $-D^{-1}\lambda(w)$.
Substituting gives \eqref{eq:quartic}. Translating by $g(w)$
leaves no linear terms in the new $u$ over $k[[w]]$. To make
the remaining quadratic block constant, successively remove every
term of total degree $j\ge3$ containing at least two $u$ factors.
The sum of those terms has the form $u^{\mathsf T}D v$ with $v$
homogeneous of degree $j-1$ and each entry divisible by the ideal
of $u$. Replace $u$ by $u-v$. This removes the specified terms
without altering lower terms or the restriction $u=0$. The
infinite composition converges in the maximal ideal topology.

For invariance consider a formal arc
$\tau w+\tau^2 b+O(\tau^3)$, where $w$ is in the Hessian kernel
and now $b$ is in the entire tangent space. The coefficient of
$\tau^2$ is zero and the coefficient of $\tau^3$ is $G_3(w)$,
independently of $b$. At a singular point of $G_3$ this cubic
value vanishes by Euler's identity. The coefficient of $\tau^4$
as a function of $b$ there is
\[
         F_4(w)+dF_3(w)b+F_2(b).
\]
There is no contribution from the unspecified third coefficient
of the arc, since $w$ is in the kernel. This expression is constant
in the $V$ directions of $b$ and has a unique stationary value
in the complementary directions, exactly $G_4(w)$. An invertible
change of formal coordinates transforms $w$ linearly and $b$ by
an affine bijection for fixed $w$. Multiplication by a unit scales
the first possibly nonzero coefficient by its constant term.
Thus the cubic and the indicated stationary value have the stated
invariance. An independent quadratic summand adds just an
independent quadratic in $b$ with stationary value zero.
\end{proof}

\begin{cor}\label{cor:residual}
Suppose $F$ is the sum of a quadratic of rank $r\ge1$ and a cubic
$C$, in $2r+1$ variables. Assume $C|_V\ne0$. If $C|_V$ is a
scalar times a cube, assume in addition that on its zero hyperplane
$W\subset V$ the quadratics $dC(w)|_U$ have no common nonzero
zero. Then the residual germ after splitting has threshold at least
$1/2$. This conclusion applies also to a residual germ obtained
after a change of coordinates and multiplication by a unit.
\end{cor}
\begin{proof}
For a noncube apply the initial cubic estimate of
Section~\ref{sec:contacts}. In the cube case $\dim W=\dim U=r$.
The quadratics on $W$ define a finite surjection $W\to U^*$.
Indeed having no common projective zero means the ideal contains
all high-degree forms. Reduction by these forms shows the
polynomial ring is a finite module over the subring generated
by the quadratics. The image is closed and of dimension $r$.
Consequently the pullback of the nonzero quadratic form
$\lambda^{\mathsf T}D^{-1}\lambda$ is not identically zero.
By Lemma~\ref{lem:splitting} the quartic on $W$ is nonzero.

Choose one direction transverse to $W$ and one direction in $W$
with nonzero quartic value, and restrict to their span. In
coordinates $z,w$ along these directions the cubic is a nonzero
multiple of $z^3$. After normalizing, weights four and three
give initial form $z^3+c w^4$ with $c\ne0$. Every other term
has strictly larger weight. The last estimate of
Section~\ref{sec:contacts} proves the claim, including the version
after a unit and coordinate change by the invariance in the lemma.
\end{proof}

\subsection{Finite gradients and smooth sections}

A cubic $C$ on an $n$-space whose projective zero set is smooth
has no nonzero critical vector by Euler's identity. Its quadratic
partial derivatives therefore define a finite affine gradient map
by the same graded argument as above. The associated projective
map is finite as well, since it is base-point-free and pulls back
the hyperplane bundle to the ample bundle $\OO(2)$. In particular
for a subspace $V$ of codimension $r$ the singular locus of the
restricted cubic has affine dimension at most $r$. Indeed the
gradient at such a vector lies in the annihilator of $V$.

We use the following elementary consequence of Bertini's theorem
in characteristic zero \cite[Chapter II, Theorem 8.18]{hartshorne}.
If a cubic on an $s$-space has affine critical locus of dimension
at most $a$ and $a+b\le s$, a general $b$-space gives a smooth
projective cubic section for $b\ge2$. Its projectivization avoids
the singular locus by the dimension inequality. Successive general
hyperplanes intersect the smooth locus smoothly. The restriction
is nonzero since a general subspace does not lie in the hypersurface.
In applications where the affine critical locus is just the
origin this includes the full space.

\subsection{Proportional nonzero differentials}

\begin{lemma}\label{lem:proportional}
Suppose $C$ defines a smooth projective cubic in $n=5$ or $7$
variables, $Q$ is a quadratic form and $v\ne0$ is a common zero
where $dQ_v$ is a nonzero multiple of $dC_v$. As a function on
the smooth projective cubic near $[v]$, the quadric has threshold
at least $1/2$ for $n=5$ and at least one for $n=7$.
\end{lemma}
\begin{proof}
Rescale $Q$ so that $F=C-Q$ is critical at $v$. The Hessian at
$v$ sends the radial vector $v$ to $2dC_v-dQ_v=dC_v$. Hence the
radial vector is isotropic for the Hessian and pairs nontrivially
with another vector. Its rank $r$ is at least two.

We relate its residual terms to the germ in the statement. Choose
a projective chart at $[v]$ with radial parameter $\rho$ equal to
one at $v$. On that chart use $u=C$ as a coordinate with further
coordinates $y$, using a representative on the chart's affine
slice. Dividing $F$ by the unit $\rho^2$ gives
\begin{equation}\label{eq:suspend}
  \rho u-Q(u,y)=
     u\left(\rho-\frac{Q(u,y)-Q(0,y)}{u}\right)-Q(0,y).
\end{equation}
The parenthesis is a coordinate vanishing at the point since
$dQ_v=dC_v$, and its derivative with respect to $\rho$ is one.
Thus the rank of the quadratic part of $Q$ on the projective
cubic is $r-2$. Splitting its quadratic part after separating the
displayed pair has the residual invariants of
Lemma~\ref{lem:splitting}, up to a scalar. In coordinates translated
at $v$, the cubic part of $F$ is $C$ itself and there is no
quartic part. We can therefore use the formula for an actual
quadratic plus cubic in those coordinates.

If $n=5,r\ge3$ or $n=7,r\ge4$, the quadratic rank on the
projective cubic suffices. For $n=7,r=2$ the Hessian kernel $V$
has dimension five and the critical locus of $C|_V$ has affine
dimension at most two by the finite gradient. Thus it admits a
smooth three-variable section, giving threshold one for the
residual germ by the initial form bound.

The remaining pairs are $(n,r)=(5,2),(7,3)$. Here $\dim V=r+1$,
and $C|_V$ cannot vanish identically by the same critical locus
bound. If it is a cube up to scalar, on its zero hyperplane
$dC$ annihilates $V$, so the complementary derivatives have no
common nonzero zero by smoothness of the original projective
cubic. Corollary~\ref{cor:residual} gives threshold at least
$1/2$ for the residual germ. For $n=7$ one additional square
remains after separating the pair in \eqref{eq:suspend}. The
square-root estimate raises the threshold to one.
\end{proof}

The projective calculation gives the same bound on the punctured
affine cone, since the radial parameter is smooth and the defining
function changes by a unit.

\section{The five-variable bound}\label{sec:five}

\begin{prop}\label{prop:five}
Let $C$ be a smooth projective cubic in five variables and $Q$
any nonzero quadratic form on that space. For $0\le j\le m\le N$,
the locus in $B_N^{\oplus5}$ given by
\[
                         \ord C\ge m,\qquad \ord Q\ge j
\]
has codimension at least $m+j/2$.
\end{prop}
\begin{proof}
We first check the boundary $C+\tfrac12 Q$ away from the origin,
writing a form for its divisor. On the smooth cubic the restriction
of $Q$ must have threshold at least $1/2$. This is immediate at a
transverse intersection and is Lemma~\ref{lem:proportional} for
nonzero proportional differentials. Suppose $dQ_v=0$. For rank at
least three the quadratic form restricted to the tangent hyperplane
has rank at least one, because restriction to a hyperplane loses
at most two in rank. This restriction is exactly the initial
quadratic on the smooth cubic.

In rank one or two write $Q=L_1L_2$ with the linear forms possibly
proportional. For each hyperplane $L_i=0$ the restriction of $C$
to that four-space has affine critical locus of dimension at most
one. It thus has a smooth three-variable section, giving threshold
one on the hyperplane. Inversion of adjunction for the hyperplane
gives log canonicity of the ambient sum of $C$ and that hyperplane
near it. The restriction is nonzero by the same critical locus
bound. Away from the hyperplane, $C$ itself is smooth off zero.
Averaging the two boundaries proves the assertion in these ranks,
since each log discrepancy is affine in the coefficients. In the
higher ranks inversion of adjunction on the smooth part of $C$
applies to the restriction already checked. Away from $C$ the
quadric with coefficient $1/2$ is log canonical by the elementary
quadratic estimate. This proves the required estimates for jets
with nonzero centre.

Here is a direct count for the origin, retaining the dependence
on the two lengths. Stratify by the minimum order $a$ of the
five entries. If $3a\ge m$, then $5a\ge m+j/2$ by $j\le m$,
so the initial zero coefficients suffice. Otherwise factor out
$t^a$ and work with a primitive vector, one whose constant is
nonzero. The remaining lengths are $m-3a$ and $(j-2a)_+$,
where $x_+=\max(x,0)$. Both fit within $N-a$. The estimate off
zero gives total codimension at least
\[
                 5a+(m-3a)+\tfrac12(j-2a)_+
                       \ge m+j/2 .
\]
This also covers $a=0$, and proves the proposition.
\end{proof}

The inequality when $j<m$ is needed for a quadratic form with two
distinct first elementary divisor orders. Counting only common
zeros of equal length would not provide the needed control of
the possible orders on the smaller quadratic block.

\section{The rank-three quadric}\label{sec:rankthree}

We next treat the singular stratum of a rank-three quadric. The
normal surface factor of the quadric permits a direct resolution.
A special case where the cubic on the kernel is a cube needs a
separate estimate for a quartic discriminant.

\begin{lemma}\label{lem:quartic}
Let $A,B,D$ be quadratic forms in three variables without a common
projective zero. Then $AD-B^2$ is nonzero and has threshold at
least $1/2$ on affine three-space.
\end{lemma}
\begin{proof}
The forms define a finite surjection of projective planes by the
ample pullback criterion. Hence the image does not lie on the
smooth conic with equation $ad-b^2=0$. If a component of the
pullback quartic has multiplicity at least three it is a line.
Call this line $z=0$. Its image must be the conic since no curve
is contracted. The restriction has degree one onto the conic since
the pullback of a hyperplane has degree two on the line, and a
hyperplane on the conic has degree two. Thus, choosing coordinates
$X,Y$ on the line by the parametrization of the conic, the
restrictions are $X^2,XY,Y^2$ up to a common scalar. Absorb this
scalar and extend $X,Y$ to the plane. Write the quadratics as
\[
             X^2+zA_1,\quad XY+zB_1,\quad Y^2+zD_1
\]
with linear $A_1,B_1,D_1$. Vanishing of the coefficient of $z$
in the quartic says
\[
                Y^2 A_1-2XYB_1+X^2D_1=0\quad\text{on }z=0.
\]
Comparing coefficients gives $A_1=2aX$, $D_1=2bY$ and
$B_1=bX+aY$ on that line. Replacing $X,Y$ by $X+az,Y+bz$
leaves only scalar multiples of $z^2$ as errors in the three
quadratics. Now vanishing of the coefficient of $z^2$ gives a
linear relation between $Y^2,-2XY,X^2$ with these three scalars
as coefficients. All vanish. This gives a common zero at
$[0:0:1]$ in the new coordinates, a contradiction.

Each component thus has multiplicity at most two. A general
projective line avoids the singularities and intersections of
the reduced components and meets them transversely. The resulting
binary quartic has threshold at least $1/2$ by
Section~\ref{sec:contacts}, proving the assertion on the original
space by the slice comparison and homogeneity.
\end{proof}

\begin{prop}\label{prop:rankthree}
Let $Q=xz-y^2$ in seven variables $(x,y,z,w)$ with $w\in k^4$.
Suppose $C$ is a cubic with $C_0(w)=C(0,0,0,w)\ne0$ as a
polynomial. Assume $C$ is smooth at all nonzero points of its
zero set with $x=y=z=0$. On the quadric $Q=0$ the divisor of
$C$ is log canonical near every such point.
\end{prop}
\begin{proof}
The quadric is the product of the normal surface cone and
four-space. Blow up the vertex of the surface cone and take the
product with four-space. The result is smooth, with the surface
resolution given by the line bundle $\OO_{\PP^1}(-2)$. The map
is crepant since the exceptional discrepancy two of the blowup of
three-space at the origin is cancelled by the multiplicity two
of the quadric under adjunction. The restriction $C_0\ne0$
ensures the exceptional divisor is not a component of the
pullback of $C$. Hence it suffices to check the pullback on the
smooth space at points over the indicated stratum.

In a chart write $(x,y,z)=s(1,u,u^2)$, using the other chart
at infinity. The equation becomes
\[
                       C_0(w)+sG(u,w,s).
\]
If $dC_0\ne0$ at the point, the divisor is smooth. Otherwise
$G(u,w,0)$, as a homogeneous quadratic in the two conic
parameters, is nonzero at the given $w$ as a polynomial. Its
three coefficients are the normal derivatives of $C$ there,
and these cannot vanish simultaneously. When the direction
under consideration is not a root, the $s$ derivative gives
smoothness. At a simple root $G$ itself is a coordinate in
place of $u$, so the product $sG$ supplies a nonsingular
quadratic pair independent of $C_0$.

At a double root use the formal implicit function theorem on
$\partial_u G$ with parameters $(w,s)$. The second derivative in
$u$ is a unit at the point. Translate to the critical section and
absorb the remaining unit multiplying the square by a formal
square root. This change fixes $s,w$ and gives
\begin{equation}\label{eq:double}
          P(s,w)+su^2,\qquad P(s,w)=C_0(w)+s\phi(w,s).
\end{equation}
Here $u$ now denotes the translated coordinate. At $s=0$ the
function $\phi(w,0)$ is the critical value of the original
quadratic in $u$. In a chart with unit leading coefficient it
equals its discriminant times a unit.

We show directly on centred jets of $(s,w)$ that the conditions
$\ord s\ge a$, $\ord P\ge j$ have codimension at least $(a+j)/2$
for $0\le a,j\le N$. When $C_0$ is not a cube up to scalar,
scale $s$ toward zero in $P$ while retaining the order condition
on $s$. For nonzero scale this is an invertible change preserving
that condition. At zero it leaves $C_0$ and gives the stronger
bound $a+j/2$ by the noncube estimate. All dimension comparisons
use the contraction by $t$ on centred jets.

Suppose $C_0=l^3$ after absorbing a scalar. The point in
$w$-space lies on $l=0$. On this three-space the three normal
derivatives of $C$ are quadratic forms without a common
projective zero. Indeed all $w$ derivatives vanish there, so a
common zero would contradict smoothness along the prescribed
stratum. By Lemma~\ref{lem:quartic} the restriction of
$\phi(w,0)$ to $l=0$ has threshold at least $1/2$ at the point.
The discriminant has the required form up to a scalar after
putting the middle coefficient equal to twice a quadratic.

Restrict the centred jets further to the linear slice $l=0$.
Here $P=s\phi$. On this slice replace $\phi(w,s)$ by
$\phi(w,0)$ by the scaling just used, dividing the scaled
product by the external scaling factor of $s$. In the limit,
for each order $b\ge a$ of $s$ the remaining requirement is
contact of length $(j-b)_+$ with $\phi(w,0)|_{l=0}$. The
codimension is at least
\[
                       b+\tfrac12(j-b)_+\ge(a+j)/2.
\]
This proves the asserted bound including $b=N$. It uses only
the formal changes on the smooth resolution.

Finally stratify solutions of \eqref{eq:double} of length $N$
by the actual orders $a$ of $s$ and $j$ of $P$, truncated at
$N$. Necessarily $j\ge a$. If $a<N$ divide by $t^a$ and the
unit part of $s$, reducing to a square equation of length $N-a$
and right side of order $j-a$. The additional codimension in
$u$ is at least
\[
                            N-a-(j-a)/2 .
\]
For $a=N$ the same lower bound is zero. Adding $(a+j)/2$ gives
$N$. This is exactly the centred contact criterion for threshold
one at the point on the resolution. Properness and crepancy
give log canonicity along the required locus downstairs.
\end{proof}

\section{Two equations in seven variables}\label{sec:seven}

Write $T$ for the symmetric trilinear polarization of the original
nine-variable cubic $f$, normalized by $T(x,x,x)=f(x)$. For
a nonzero $p$ on the cone, choose a complement $E$ to $kp$ in
the hyperplane $H_p=\ker df_p$. Define on $E$
\[
                 Q(v)=T(p,v,v),\qquad C(v)=f(v).
\]
Then $\dim E=7$, and on the hyperplane one has
\begin{equation}\label{eq:tangentform}
                    f(zp+v)=3zQ(v)+C(v).
\end{equation}
Our second application of the seven-variable estimate will involve
exactly this pair, for which $C$ need not be smooth.

\subsection{The critical locus on the quadratic kernel}

\begin{lemma}\label{lem:kernel}
For a pair as in \eqref{eq:tangentform}, let $r=\rank Q$ and
$V=\rad Q$, the kernel of its polar bilinear form. Then
$dC_v\ne0$ for every $0\ne v\in V$, and the affine critical
locus of $C|_V$ has dimension at most $r$. In particular if $Q=0$
the projective cubic on $E$ is smooth.
\end{lemma}
\begin{proof}
The projective tangent section on $\PP(H_p)$ has finitely many
singular points. The gradient of $f$ at any such point is a
multiple of $df_p$, and the projective gradient map is finite.
For $v\in V$ with $dC_v=0$ the derivatives of the right hand
side of \eqref{eq:tangentform} vanish at every $zp+v$. If $v\ne0$
this gives an entire projective line of singularities by closure,
which is impossible.

For $v$ in the critical locus of $C|_V$, the original differential
$df_v$ annihilates $V$ and also $p$ since $Q(v)=0$. Its projective
image on nonzero vectors lies in
$\PP((kp+V)^\perp)$, where the perpendicular denotes the
annihilator in the dual of the nine-space. This projective space
has dimension $r$. The image avoids $[df_p]$, since that equality
would force $dC_v=0$. It is a closed projective subset and hence
has dimension at most $r-1$ or is empty. Finiteness of the
gradient preserves dimension. Passing back to the affine cone
gives the stated bound.
\end{proof}

\begin{prop}\label{prop:seven}
Let $Q$ be a quadratic of rank at least two and $C$ a cubic on
a seven-space. Assume either that the projective cubic is smooth
or that the pair, up to nonzero constants, is obtained from
\eqref{eq:tangentform}. For every $N\ge1$ the equations
\[
                     Q(y)=C(y)=0\quad\text{in }B_N
\]
have codimension at least $2N$ in $B_N^{\oplus7}$.
\end{prop}

\subsection{Rank two and points on the kernel}

\begin{proof}[Proof of Proposition~\ref{prop:seven}, first part]
Put $V=\rad Q$ and $r=\rank Q$. In both situations the critical
locus of $C|_V$ has affine dimension at most $r$, by
Lemma~\ref{lem:kernel} or the finite gradient of $C$. If $r=2$,
the five-dimensional $V$ contains a three-space on which $C$
defines a smooth projective cubic. Restrict the variables to
that space and a complementary nondegenerate pair for $Q$.
Scale both variables of the pair by a parameter, dividing the
quadratic by the square of the parameter. The limiting system
has disjoint variables. The quadratic is a product of distinct
linear forms and the cubic is smooth projectively on the
three-space. Each gives codimension at least $N$ by
Section~\ref{sec:contacts}. The two comparisons by restriction
and degeneration prove the estimate for $r=2$.

For $r\ge3$ we will prove log canonicity of the ambient boundary
$Q+C$ near the nonzero common zeros. The quadric is irreducible
and normal, being a hypersurface with singular locus of
codimension at least two in it. The cubic cannot be divisible by
$Q$. For a smooth projective cubic this follows from smoothness,
and for \eqref{eq:tangentform} such divisibility would give a
quadric times a linear form on the tangent section, with
positive-dimensional projective singular locus.

At a nonzero common zero $v\in V$, the cubic is smooth by the
hypotheses or Lemma~\ref{lem:kernel}. For $r\ge4$ the restriction
of the quadratic to its tangent hyperplane has rank at least two.
It is the quadratic initial term of the restriction to the cubic.
Inversion of adjunction on that smooth cubic gives the required
log canonicity. For $r=3$ use Proposition~\ref{prop:rankthree},
after a linear change of variables. The restriction $C|_V$ is
nonzero because $V$ has dimension four and the critical locus of
the restriction has dimension at most three. The hypotheses of
that proposition hold along the full nonzero part in question.
Inversion of adjunction for the normal quadric now yields the
ambient assertion.
\end{proof}

\subsection{Changing the point of tangency}

\begin{proof}[Proof of Proposition~\ref{prop:seven}, conclusion]
At a nonzero common zero with $dQ_v\ne0$, independent
differentials give a simple normal crossing. If the original
projective cubic on the seven-space is smooth, the remaining case
is covered by Lemma~\ref{lem:proportional} and adjunction on the
cubic. Consider instead the tangent pair
\eqref{eq:tangentform} with $dC_v$ proportional to $dQ_v$,
possibly zero. There is a unique $z_0$ with
\[
                          3z_0 dQ_v+dC_v=0.
\]
Then $p'=z_0p+v$ is a singular point of the tangent section
because $Q(v)=C(v)=0$. The ambient projective hypersurface
defined by $f$ is smooth. Therefore $df_{p'}$ is nonzero and
has the same kernel $H_p$ as $df_p$.

We compare two charts of that projective hyperplane near $[p']$.
First use a chart normalizing one nonzero coordinate of $v$ on
$E$. On this chart $Q$ is a smooth parameter $u$ since $dQ_v$
annihilates the radial vector and is nonzero. In further coordinates
$y$ the equation is
\[
    3zu+C(u,y)=
      u\left(3z+\frac{C(u,y)-C(0,y)}{u}\right)+C(0,y).
\]
The expression in parentheses vanishes at the point and serves
as another coordinate. Thus the germ is the sum of a nonsingular
quadratic pair and the germ of $C$ on the projective quadric.
Next choose a complement to $kp'$ inside the same tangent
hyperplane and normalize the coefficient of $p'$ to one. The
germ of the tangent section is now a quadratic plus a cubic
$3Q'+C'$ in seven variables, where $Q',C'$ are the tangent
data at $p'$. These charts differ by an invertible change of
coordinates and multiplication of the equation by a unit.
The rank $r'$ of $Q'$ is at least two by the first chart.

If $r'\ge4$, the residual function $C(0,y)$ after separating
the pair has quadratic rank at least two. If $r'=2$,
Lemma~\ref{lem:kernel} applied at $p'$ gives a five-dimensional
kernel on which the restricted cubic admits a smooth
three-variable section. Its cubic term is the initial term of
$C(0,y)$ up to linear coordinates and scalar by
Lemma~\ref{lem:splitting}. This gives threshold one.

For $r'=3$ the kernel has dimension four, and the bound on the
critical locus ensures that $C'$ on it is nonzero. If this
restriction is a cube up to scalar, its zero hyperplane has
the property required by Corollary~\ref{cor:residual}. Indeed
a common nonzero zero of the complementary derivatives there
would annihilate all of $dC'$ in the quadratic kernel, impossible
by Lemma~\ref{lem:kernel}. Thus in both the cube and noncube
cases the residual germ after splitting all three quadratic
directions has threshold at least $1/2$. The first chart separated
only two directions. Adding the remaining square raises the
threshold of $C(0,y)$ to one. The argument uses only the
invariants of the two low terms established in
Lemma~\ref{lem:splitting}.

This proves the desired threshold on the smooth quadric near
$v$, allowing the radial parameter as well. Adjunction on the
quadric proves log canonicity of the sum near every remaining
nonzero common zero. Thus primitive vectors have the two
prescribed contact bounds whenever both lengths are positive.

Finally stratify an arbitrary vector by its minimum order $a$.
If $3a\ge N$ its initial coefficients already impose
$7a\ge2N$. Otherwise the primitive vector after division by
$t^a$ has required contact lengths $N-2a$ and $N-3a$, both
positive. The preceding boundary estimate gives total
codimension at least
\[
                  7a+(N-2a)+(N-3a)=2N+2a .
\]
This finishes the proof in all ranks.
\end{proof}

\section{One edge over a truncated valuation ring}\label{sec:edge}

Use nine variables for $f$ and keep $B_N=k[t]/(t^N)$. A vector
$p\in B_N^{\oplus9}$ is primitive if $p_0=p\bmod t$ is nonzero.
Write
\[
        H_p=\ker T(p,p,-),\qquad
        D_p=T(p,-,-)|_{H_p\times H_p}.
\]
The first is a free hyperplane with a free complement since the
gradient at $p_0$ is nonzero. The second is a symmetric bilinear
form. Over $B_N$ one can diagonalize it by congruence, with
diagonal entries $t^{a_i}$, $0\le a_1\le\cdots\le a_8\le N$,
where $t^N$ denotes zero. To see this, choose an entry of least
order. If no diagonal entry has this order, evaluating on the
sum of two basis vectors gives a diagonal entry of that order
since two is invertible. It divides all other entries, so
simultaneous row and column operations clear the rest of its row
and column. Every unit has a square root by successive solution
over $k$, and induction gives the assertion. The orders are
intrinsic. For example the dimensions over $k$ of the images
of the matrix reduced at each length $b\le N$ are
$\sum_i(b-a_i)_+$, determining the list.

Write
\[
                       a=a_1,\qquad h=h(p)=a_2.
\]
The following lemma is the transition estimate for the path.

\begin{lemma}\label{lem:edge}
For fixed primitive $p$, impose on $q\in B_N^{\oplus9}$ the three
conditions
\begin{equation}\label{eq:edge}
  \ord T(p,p,q)\ge l,\qquad
  \ord T(p,q,q)\ge u,\qquad \ord f(q)\ge v
\end{equation}
for $0\le l,u,v\le N$. Their codimension is at least
$l+u+v-h$. If the first $b$ coefficients of $q$ have already
been fixed, the codimension in the remaining coefficients is
at least
\[
                         l+u+v-h-6b .
\]
\end{lemma}

\subsection{Restriction of the hyperplane}

First take $l=u=v=N$. The linear equation gives exactly $N$
conditions and leaves $H_p$. We seek at least $2N-h$ further
conditions there. If $h=N$, discard the quadratic and specialize
the cubic on $H_p$ to its constant-coefficient form on $H_{p_0}$.
For clarity, in a chosen basis of $H_p$ replace each coefficient
series $c(t)$ of the cubic by $c(\lambda t)$. At nonzero
$\lambda$ the condition is transported by the automorphism of
$B_N$ substituting $\lambda t$ for $t$, and at zero it is the
ordinary cubic on $H_{p_0}$. The hyperplane section of a smooth
projective cubic has finite projective singular locus by the
finite gradient. It therefore admits a smooth three-variable
section. This gives $N=2N-h$ conditions by
Section~\ref{sec:contacts}.

Suppose $h<N$. Restrict the remaining two equations to a general
free rank-seven summand $E$ of $H_p$. This gives a lower bound
on their codimension by homogeneity in $q$. We explain how to
choose $E$ keeping the first two diagonal orders. Lift the
diagonalized matrix to $k[[t]]$, using zero for a zero entry.
The least entry order is $a$ and the least two-rowed minor order
is $a+h$. Under any restriction these orders cannot decrease,
by expansion of minors. They are attained by retaining the
first two basis directions among seven. Attainment of both
orders is an open condition on constant matrices of seven
columns in this chosen basis. It detects the two orders even
when $a+h\ge N$ since changing an entry by a multiple of $t^N$
changes every two-rowed minor by a multiple of $t^{N+a}$, and
$a+h<N+a$. Equivalently one can lift the diagonalization of a
restricted matrix and compare the same minors over $k[[t]]$.

In the case $f(p_0)=0$ require in addition that $E_0$ be
complementary to $kp_0$ in $H_{p_0}$. If $f(p_0)\ne0$, require
the cubic on $E_0$ to be smooth projectively, possible by the
finite singular locus of the hyperplane section and Bertini.
These are nonempty open conditions on the same irreducible
space of independent frames, and hence may be imposed together.
Write $C=f|_E$, $Q=T(p,-,-)|_E$ for the two polynomials with
coefficients in $B_N$, now evaluating the bilinear form on the
diagonal. We use a subscript zero for their reductions modulo $t$.

\subsection{Equal first two orders}

When $a=h<N$, the quadratic is $t^h\widetilde Q$, where
$\widetilde Q_0$ has rank at least two. Choose any lifts to
length $N$ of the divided coefficients. We impose lengths
$N-h$ on $\widetilde Q$ and $N$ on $C$. Simultaneously specialize
the coefficients of these two forms by $t\mapsto\lambda t$ as
above. At zero the pair is $\widetilde Q_0,C_0$. If $p_0$ lies
on the cone and $h=0$, this is the tangent pair of
Section~\ref{sec:seven}. If $p_0$ lies on the cone and $h>0$,
the original tangent quadratic $Q_0$ is zero, so $C_0$ is smooth
projectively by Lemma~\ref{lem:kernel}. In all other cases $C_0$
was chosen smooth. By Proposition~\ref{prop:seven} equal lengths
$N$ give codimension at least $2N$. Dropping $h$ scalar equations
of the quadratic loses at most $h$ by homogeneity. Specialization
therefore gives the required $2N-h$ lower bound.

\subsection{Unequal first two orders}

Now $a<h<N$. In diagonalizing coordinates write
\[
              Q(t,x,y)=t^a x^2+t^h Q'(t,y),
                    \qquad y\in B_N^{\oplus6},
\]
where $Q'(0,y)$ is nonzero. The notation $t$ indicates
coefficient dependence only. Replace $t$ in coefficients by
$\lambda^2 t$, replace the first vector coordinate $x$ by
$\lambda^{h-a}x$, and divide the quadratic by $\lambda^{2h}$.
There are no negative powers in the result. The cubic is
transformed by the same substitutions without division.
For nonzero $\lambda$ the simultaneous changes come from
substitution in the truncated ring and an invertible scalar
change in one variable. The limiting pair is
\begin{equation}\label{eq:unequal}
               t^a x^2+t^h Q'(0,y),\qquad C(0,0,y).
\end{equation}

The cubic on the six-space of $y$ admits a smooth five-variable
section. If $C_0$ is smooth on the seven-space, a hyperplane
section has at most finitely many projective singular points.
Otherwise $p_0$ is on the cone. For $a=0$ the original tangent
quadratic has rank one on $E_0$, and its six-dimensional kernel
is exactly the space in question. Lemma~\ref{lem:kernel} bounds
the affine critical locus of the cubic restriction by one.
For $a>0$ the original quadratic is zero and the same lemma
already gives smoothness on the seven-space. Thus a general
five-space works in every case. Choose it also keeping $Q'(0,y)$
nonzero, which is another nonempty open condition.

Restrict \eqref{eq:unequal} to this five-space and the $x$ line.
Stratify by
\[
                         j=\min(N-h,\ord Q'(0,y)).
\]
By Proposition~\ref{prop:five} the conditions on $y$ alone have
codimension at least $N+j/2$. After division by $t^a$ the
square equation in $x$ has length $N-a$ and right hand side of
order $h-a+j$ truncated at that length. The square-root bound
therefore gives total codimension at least
\[
           N+j/2+N-a-\tfrac12(h-a+j)
               =2N-\tfrac12(a+h)\ \ge\ 2N-h .
\]
Returning to $H_p$ and adding its linear codimension proves
the equal-length estimate of Lemma~\ref{lem:edge}.

\subsection{Unequal lengths and prescribed coefficients}

\begin{proof}[Completion of Lemma~\ref{lem:edge}]
All scalar equations are homogeneous in the entries of $q$, with
the other vector fixed. Restoring the omitted coefficients of the
three equations can increase codimension by at most
$3N-l-u-v$. This proves the first assertion.

For the second write $q=q_{<b}+t^b y$ with $q_{<b}$ the fixed
polynomial prefix. Use the terms of the designated highest degrees
one, two and three in $y$ in the scalar equations. They are the
coefficients of $t^b T(p,p,y)$, $t^{2b}T(p,y,y)$ and
$t^{3b}f(y)$, respectively. The inhomogeneous comparison in
Section~\ref{sec:contacts} bounds codimension below by that for
the three equations with lengths
\[
                    (l-b)_+,\qquad (u-2b)_+,\qquad (v-3b)_+ .
\]
Coefficients of $y$ of order at least $N-b$ are unused, so
adding them as free variables permits the estimate at length
$N$. The sum of the displayed lengths is at least
$l+u+v-6b$, as required.
\end{proof}

\section{The second elementary divisor}\label{sec:smith}

The estimate of Lemma~\ref{lem:edge} allows a loss of $h(p)$
at an outgoing edge. We now bound the dimension of the locus
where this loss can occur, using only the first $h(p)$
coefficients of $p$.

\begin{prop}\label{prop:smith}
For $0\le b\le N$ the prefixes of length $b$ of primitive vectors
$p$ with $h(p)\ge b$ have codimension at least $7b$ in
$B_b^{\oplus9}$, with the assertion for $b=0$ interpreted as
vacuous.
\end{prop}
\begin{proof}
Let $b>0$. After reduction to $B_b$ at most one diagonal entry
of $D_p$ is nonzero. The hyperplane remains free and commutes
with this reduction, since a coefficient of the defining
functional is a unit. Work locally in a regular frame of $H_p$,
obtained by solving for one coordinate using such a coefficient.
Stratify by the symmetric diagonal type over $B_b$.
There are finitely many types. Each is a single congruence orbit
by the diagonalization already proved. The rank descriptions
using the reductions at each length show the strata are locally
closed.

Fix a point of one stratum and diagonalize the form there. The
last seven basis vectors generate a free summand in its radical
over $B_b$. The derivative of the form along the stratum,
evaluated on every pair of these seven vectors, is zero in $B_b$.
Indeed the group of invertible eight-by-eight matrices over $B_b$
is an open algebraic group in affine coefficient space. In
characteristic zero the tangent space to its orbit is the image
of the derivative of the action, by separability of the orbit map
\cite{borel}. The resulting matrix variations are
$U^{\mathsf T}D_p+D_p U$, zero on radical pairs. Work with the
reduced stratum so its map factors through the orbit. In taking
derivatives we keep the diagonalizing matrix fixed relative to the
regular frame at this point.

We show that the constant term of these derivative conditions
imposes at least seven independent restrictions on a variation
$\delta\in k^9$. Write $p_*=p_0$, $H=H_{p_*}$ and let $K\subset H$
be the seven-space obtained by reducing the chosen radical
summand. For $v\in K$ we have
\begin{equation}\label{eq:c}
             T(p_*,v,-)=c(v) T(p_*,p_*,-)
\end{equation}
for a linear functional $c$ on $K$, since the left side
annihilates $H$. A variation $\dot v$ keeping $v$ in the
moving hyperplane satisfies
\[
                   T(p_*,p_*,\dot v)=-2T(p_*,\delta,v).
\]
Differentiating the quadratic form on the moving pair $v,w\in K$
and using \eqref{eq:c} thus gives
\begin{equation}\label{eq:derivative}
   T(\delta,v,w)
      -2c(w)T(p_*,\delta,v)-2c(v)T(p_*,\delta,w).
\end{equation}

If $f(p_*)\ne0$, evaluation of \eqref{eq:c} on $p_*$ gives
$c(v)=0$. On diagonal pairs the linear functionals of $\delta$
in \eqref{eq:derivative} are then one third of the gradients
of $f$ at vectors of $K$. The gradient map is finite, so its
image on $K$ has dimension seven. Its linear span has dimension
at least seven as well.

If $f(p_*)=0$, restrict variations first to $\delta\in H$. Both
correction terms vanish. Project $K$ along $kp_*$ onto a fixed
complement $E$ in $H$, obtaining $K'\subset E$. The vector $p_*$
itself is in the radical of the restriction to $H$. Hence
$K'$ lies in the radical of the tangent quadratic, and
$T(\delta,v,w)$ on these variations depends only on the
projections of $v,w$. For $0\ne v'\in K'$ the gradient $df_{v'}$
restricted to $H$ cannot vanish. In fact its restriction to
$E$ is $d(f|_E)_{v'}$, nonzero by Lemma~\ref{lem:kernel}.
Thus the restricted gradients define a base-point-free system of
quadratics on $K'$, and their span in $H^*$ has dimension at least
$\dim K'$ by finiteness of this quadratic map onto its image.
This gives at least six conditions, and seven if $\dim K'=7$.
If $\dim K'=6$, then $p_*\in K$ and $c(p_*)=1$. The derivative
on $(p_*,p_*)$ is $-3T(p_*,p_*,\delta)$, nonzero on the full
space and vanishing on $H$. It supplies an independent seventh
condition.

Finally the derivative map over $B_b$ is linear over $B_b$ in
the nine entries of the variation. This follows either by
differentiating the formula for a moving basis using a unit
denominator or by repeating \eqref{eq:c} and its differentiation
over $B_b$. It reduces modulo $t$ to the map just considered.
A nonzero seven-rowed minor of that reduction lifts to a unit
minor over $B_b$. Consequently its rank as a $k$-linear map on
the coefficient spaces is at least $7b$. The tangent space of
each reduced stratum is in its kernel, proving the dimension
bound on every stratum and hence their finite union.
\end{proof}

\section{The path estimate}\label{sec:path}

Continue with nine variables. Fix $N\ge1$ and let $d\ge0$ be
the number of edges. Consider $x_0,\ldots,x_d\in B_N^{\oplus9}$.
At each vertex impose $f(x_i)=0$. On each successive pair impose
\begin{equation}\label{eq:polar}
 T(x_i,x_i,x_{i+1})=T(x_i,x_{i+1},x_{i+1})=0\qquad(0\le i<d).
\end{equation}
These are equations over $B_N$, so each may contribute as many
as $N$ scalar equations. In addition, require $x_0(0)=0$.

\begin{prop}\label{prop:path}
In the full affine space of dimension $9N(d+1)$ the path just
defined has codimension at least $(3d+1)N+3$.
\end{prop}

\begin{proof}
Stratify by $r_i=\ord x_i$, the minimum of the orders of its
entries, with order $N$ for the zero vector. Write
$x_i=t^{r_i}p_i$ with $p_i$ primitive. For each fixed $x_i$
of the indicated order, the possible $p_i$ form a fibre of
dimension $9r_i$. For $r_i=N$ the fibre is the entire open
primitive locus. We may therefore count codimension in the full
product of primitive loci and add $9\sum_i r_i$ to the result.
This observation also allows us to keep all coefficients of the
$p_i$ available when their corresponding $x_i$ vanish.

With $a_+=\max(a,0)$, the orders needed at the vertices and edges
in the primitive variables are
\begin{align*}
 F_i&=(N-3r_i)_+,\\
 L_i&=(N-2r_i-r_{i+1})_+,\qquad
 U_i=(N-r_i-2r_{i+1})_+ .
\end{align*}
In particular the three orders required from a new $p_{i+1}$
are $L_i,U_i,F_{i+1}$, in the order of \eqref{eq:edge}.
Refine the stratification by fixing the values $h_i=h(p_i)$
of the second elementary divisor order. These conditions on
lifts need not descend to $x_i$. We estimate the union of the
refined strata upstairs before subtracting the fibre dimensions.

By Proposition~\ref{prop:smith} the first $h_0$ coefficients of
$p_0$ have codimension at least $7h_0$. For a fixed such prefix
the equation of order $F_0$ imposes at least $(F_0-h_0)_+$
further conditions. When $h_0>0$ the nonzero gradient at the
leading vector permits successive solution of one linear
equation per coefficient. When $h_0=0<F_0$ the leading vector
itself lies on the smooth punctured cone, which first costs
one condition. Thus the initial codimension is at least
$F_0+6h_0$.

Fix a partial path through $p_i$. The prefix of $p_{i+1}$ of
length $h_{i+1}$ costs at least $7h_{i+1}$ by the same
proposition. Over each such prefix the lower bound of
Lemma~\ref{lem:edge} for the remaining codimension is
\[
            L_i+U_i+F_{i+1}-h_i-6h_{i+1}.
\]
This bound is valid even when the right hand side is negative.
Taking the maximum possible fibre dimension over all prefixes
and then over partial paths gives a contribution of at least
$L_i+U_i+F_{i+1}-h_i+h_{i+1}$. Summing and restoring the order
conditions gives
\[
  \codim\ \ge\
  9\sum_{i=0}^d r_i+\sum_{i=0}^d F_i+
  \sum_{i=0}^{d-1}(L_i+U_i)+5h_0+h_d .
\]
For $d=0$ the last two terms still add up to $6h_0$.

Replacing each positive part by its argument can only weaken
the estimate. Each $r_i$ then appears with coefficient
$9-3-3\deg(i)$, where $\deg(i)$ is its degree in the path.
The coefficient is nonnegative everywhere and at least three
at $i=0$. As $r_0\ge1$, the desired extra three conditions follow.
The stratifications used only finitely many orders, so this holds
for the original locus.
\end{proof}

Two features of this count are useful. The term $h_i$ can have
size $N$ even on a primitive vector, so a bound independent of
the preceding vertex would lose too much. Also, merely bounding
the minimum of the fibre codimension and the prefix codimension
would fail to give the cancellation in the sum. The estimate
with a prescribed prefix supplies both contributions on the
same stratum.

\subsection{Degenerating the coefficients of one parameter}

Let $R=k[s,t]/(s^M,t^N)$ with $M,N\ge3$ and $D=MN$. Express
$x\in R^{\oplus9}$ as $\sum_{i=0}^{M-1}s^i x_i(t)$. We now
impose $x_0(0)=0$ and the $M$ coefficients over $B_N$ of $f(x)$.
Replace $x_i$ by $\lambda^{i^2}x_i$ and divide the coefficient
of $s^j$ by the smallest power of $\lambda$ appearing among
all triples of nonnegative indices with sum $j$. At $\lambda=0$
only triples whose indices differ by at most one survive.
Indeed moving one unit from a larger to a smaller index at
distance at least two strictly decreases the sum of squares.
The three successive equations in this specialization are
\[
\begin{array}{c|l}
 j & \text{coefficient}\\ \hline
 3i & f(x_i)\\
 3i+1 & 3T(x_i,x_i,x_{i+1})\\
 3i+2 & 3T(x_i,x_{i+1},x_{i+1}).
\end{array}
\]
All scalar equations are homogeneous in the vector entries, and
the centre condition is linear. Thus the special codimension
bounds the original one from below. For example one may
projectivize in those entries and use upper semicontinuity for
the resulting proper family, allowing an empty projective fibre
when the affine cone is the origin.

Let $d=\lceil(M-1)/3\rceil$. For $M\ge3$ this uses only available
rows $x_0,\ldots,x_d$. Complete the displayed list through index
$3d$ by adding at most two equations over $B_N$. Rows with
indices above $d$ are free. By Proposition~\ref{prop:path} and
the height bound for the added equations, the special codimension
in the full space is at least
\[
       (3d+1)N+3-(3d+1-M)N=D+3 .
\]
Here each component meets the added equations at the origin,
since all components are cones. This ensures the height bound
applies also to a component of largest dimension.

Inside $\mm_R^{\,\oplus9}$ this gives codimension at least $D-6$.
Conversely $f(x)$ on this subspace lands in $\mm_R^3$, of
dimension $D-6$ since all six monomials of total degree less
than three survive in $R$. We have proved the exact identity
\begin{equation}\label{eq:square}
 \codim_{\mm_R^{\,\oplus9}}\{f(x)=0\}=D-6 .
\end{equation}
The additional centre condition at the start of the path gave
exactly the improvement needed here. A lower bound of $D$ in the
full space would leave three coefficients unaccounted for.

\section{From rectangles to arbitrary tests}\label{sec:quotient}

\subsection{Restriction and passage to a quotient}

When $n>9$ a general nine-dimensional vector subspace cuts a
smooth projective cubic by Bertini's theorem. Restrict each
coefficient of $x$ to this subspace. The restricted zero locus
in $\mm_R^{\,\oplus9}$ has codimension $D-6$ by
\eqref{eq:square}. Intersecting a maximal component with this
linear section drops dimension by at most the codimension of the
section, as the component contains the origin. This proves
\eqref{eq:square} with $9$ replaced by $n$ in the ambient space.
In particular all the scalar coordinates of $f$ in any fixed
basis of $\mm_R^3$ give a homogeneous regular sequence. Indeed
their ideal has height equal to their number in a polynomial
ring. Localizing at the homogeneous maximal ideal gives a partial
system of parameters in a Cohen--Macaulay ring, and regularity
there detects regularity of the graded sequence globally.

Now let $\edim A\le2$. Lifts of generators of
$\mm_A/\mm_A^2$ generate $A$ as a $k$-algebra by nilpotence,
using zero as an extra generator when necessary. Choose $M,N$
large enough, both at least three, to get a surjection
$\rho:R\to A$. It induces surjections on the maximal ideals and
their third powers. With $L$ and $q$ as in Theorem~\ref{th:cubic},
lift a basis of $\mm_A^3$ to $\mm_R^3$ and complete by a basis
of the kernel there. The first $L-q$ coordinates of $f$ in
this basis are precisely the pullbacks of the coordinates of
$f$ on $\mm_A^{\,\oplus n}$. They form an initial subsequence
of the regular sequence above. Since the linear projection
$\mm_R^{\,\oplus n}\to\mm_A^{\,\oplus n}$ adds only free
coordinates to the zero locus, we obtain
\[
 \dim\pi_A^{-1}(0)=n(L-1)-(L-q)=(n-1)L-n+q.
\]
The same height argument gives the complete intersection assertion
inside $\mm_A^{\,\oplus n}$, including the case $\mm_A^3=0$.
The proof uses only the surjection of algebras, so the relations
defining its kernel may mix degrees.

\subsection{Global properties and flatness}

The punctured cone is smooth and irreducible. Indeed two
nonconstant projective factors would meet and give a singular
point, and a repeated factor is likewise impossible. The part
of $J_A(X)$ over the punctured cone is smooth and irreducible
of dimension $(n-1)L$ by the smooth description of jets.
Every component of $J_A(X)$ has dimension at least $(n-1)L$
by the $L$ equations in $nL$ variables. Since $q\le6$, the
vertex fibre has strictly smaller dimension. Consequently
every component meets the smooth open part and there is just one.
The full $L$ equations have height $L$ and form a regular sequence.
In particular the scheme is Cohen--Macaulay and generically
reduced, so it is reduced. The possible nonsmooth locus has
codimension $n-q\ge3$, and Serre's criterion gives normality.

At a vertex jet the differential of $f:A^{\oplus n}\to A$
has image in $\mm_A^2$ since every partial derivative is
quadratic. It cannot be surjective. The Jacobian criterion
for the complete intersection therefore identifies the entire
vertex fibre as the singular locus set-theoretically.

We record why the two maps in Theorem~\ref{th:cubic} are flat
over the whole target. In either case write $S$ for the
polynomial ring on the source and $g_1,\ldots,g_c$ for the
homogeneous regular sequence of scalar cubics. Choose homogeneous
lifts of a graded vector space basis of $S/(g_1,\ldots,g_c)$,
and let $V$ be their span. Multiplication defines
\[
       k[z_1,\ldots,z_c]\otimes_k V\longrightarrow S,
       \qquad z_i\longmapsto g_i
\]
as a module map, with $\deg z_i=3$. It is surjective by induction
on degree after reduction modulo the sequence. The Hilbert series
of the quotient is $(1-u^3)^c$ times that of $S$, by successive
multiplication exact sequences. Hence the map is an isomorphism
in each degree. We have freeness of positive rank, proving
faithful flatness, also for the empty sequence.

\subsection{Why eight variables cannot suffice}

Take $R=k[s,t]/(s^{3a},t^{3a})$ for an integer $a\ge6$ and
$D=(3a)^2$. Require each coordinate of $x$ to lie in $\mm_R^a$.
The cost is $na(a+1)/2$ scalar conditions. On this subspace the
cubic takes values in $\mm_R^{3a}$, so at most
$D-3a(3a+1)/2$ further equations remain. Their common zero
locus contains the origin and has dimension at least
\[
 (n-1)D+\frac{3a(3a+1)-na(a+1)}{2}.
\]
The correction is positive for $n\le8$ because it is then at
least $a(a-5)/2$. For $n\ge2$ the nonempty smooth part of the
cone away from the vertex still gives an open jet locus of
dimension $(n-1)D$. Thus the rectangular jet scheme fails even
to be pure-dimensional. This completes Theorem~\ref{th:cubic}.

For the cones under discussion, Theorems~\ref{th:limit} and
\ref{th:cubic} imply
\[
   \alpha_2(X)=\beta_2(X)=\gamma_2(X)=n-1\qquad(n\ge9).
\]
For $2\le n\le8$ all three quantities exceed $n-1$. These
comparisons concern dimensions only. At the threshold the
integrality assertion required the extra estimate at the vertex.

\section{Minimal log discrepancies of ordinary jets}\label{sec:discrepancy}

\begin{proof}[Proof of Corollary~\ref{th:mld}]
Put $M=m+1$. The variety $Y=J_m(X)$ is an integral normal
complete intersection of codimension $M$ in $U=\A^{nM}$.
Write $I_Y$ for its ideal. The singular locus $W$ is the
closed set of jets centred at the vertex. By inversion of
adjunction for local complete intersections and the contact
formula in the smooth ambient space
\cite[Remark 7.5 and Theorem 8.1]{em}, we have
\begin{align*}
 \mld_W(Y)&=\mld_W(U,I_Y^M)\\
 &=\inf_{N\ge1}\left(
 nMN-\dim\{y\in J_{N-1}(Y):y(0)\in W\}-MN
 \right).
\end{align*}
Indeed $\ord I_Y\ge N$ is exactly the condition on an ambient
arc to give an $(N-1)$-jet of $Y$, and the smooth ambient jet
space has dimension $nMN$. The contact order for the ideal
of $W$ may be taken to be one, since only containment of the
centre is imposed. If one also admits order zero for $I_Y$,
this contributes $\codim_U W$, no smaller than the term for
$N=1$.

By the representing property, $J_{N-1}(Y)$ is the jet scheme
for $A=k[s,t]/(s^M,t^N)$. The condition $y(0)\in W$ is precisely
vanishing of the constant term in both variables together.
Formula \eqref{eq:vertex} gives the expression under the
infimum as
\[
       n-q(M,N),\qquad
       q(M,N)=\#\{(i,j)\in\Z_{\ge0}^2:
                       i<M,\ j<N,\ i+j<3\}.
\]
For fixed $M$ the largest value of $q(M,N)$ occurs already at
$N=3$. The three rows $i=0,1,2$ contribute respectively three,
two and one whenever present. This gives $n-3,n-5,n-6$ for
$M=1,M=2,M\ge3$, respectively.

Finally, every exceptional divisor over $Y$ with centre
contained in $W$ has log discrepancy at least $n-6\ge3$.
For a centre meeting the smooth open set the log discrepancy
is at least two, as the centre of an exceptional divisor there
has codimension at least two. Since $Y$ is Gorenstein, these
bounds give terminal singularities.
\end{proof}


\begin{thebibliography}{99}\raggedright

\bibitem{borel}
A. Borel, \emph{Linear Algebraic Groups}, second enlarged edition,
Graduate Texts in Mathematics 126, Springer, 1991.

\bibitem{elm}
L. Ein, R. Lazarsfeld and M. Musta\c{t}\u{a},
\emph{Contact loci in arc spaces}, \arxiv{math/0303268}.

\bibitem{homogeneous}
L. Ein and M. Musta\c{t}\u{a},
\emph{The log canonical threshold of homogeneous affine
hypersurfaces}, \arxiv{math/0105113}.

\bibitem{em}
L. Ein and M. Musta\c{t}\u{a},
\emph{Jet schemes and singularities}, \arxiv{math/0612862}.

\bibitem{emy}
L. Ein, M. Musta\c{t}\u{a} and T. Yasuda,
\emph{Jet schemes, log discrepancies and inversion of adjunction},
\arxiv{math/0209392}.

\bibitem{hartshorne}
R. Hartshorne, \emph{Algebraic Geometry},
Graduate Texts in Mathematics 52, Springer, 1977.

\bibitem{ishii}
S. Ishii, \emph{Geometric properties of jet schemes},
\arxiv{1003.4874}.

\bibitem{isw}
S. Ishii, A. Sannai and K.-i. Watanabe,
\emph{Jet schemes of homogeneous hypersurfaces}, \arxiv{1109.5321}.

\bibitem{kawakita}
M. Kawakita, \emph{Inversion of adjunction on log canonicity},
\arxiv{math/0511254}.

\bibitem{canonical}
M. Musta\c{t}\u{a},
\emph{Jet schemes of locally complete intersection canonical
singularities}, \arxiv{math/0008002}.

\bibitem{pairs}
M. Musta\c{t}\u{a},
\emph{Singularities of pairs via jet schemes}, \arxiv{math/0102201}.

\bibitem{survey}
M. Musta\c{t}\u{a},
\emph{The dimension of jet schemes of singular varieties},
\arxiv{1404.7731}.

\end{thebibliography}
\end{document}